\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=28mm,top=26mm,bottom=27mm,headheight=15pt,headsep=25pt,footskip=30pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{navy}{HTML}{163B50}
\definecolor{teal}{HTML}{16645F}
\usepackage[colorlinks=true,linkcolor=navy,citecolor=teal,urlcolor=black]{hyperref}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newif\ifblind
\ifdefined\Anonymous\blindtrue\fi
\newcommand{\papertitle}{The Distance between the Nucleolus and the Weights in Proper Weighted Voting Games}
\hypersetup{pdftitle={\papertitle},pdfkeywords={nucleolus, weighted voting, proper games, minimum integer representation}}
\ifblind\else\hypersetup{pdfauthor={Atsuhito Doi}}\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\norm}[1]{\lVert #1\rVert_1}

\begin{document}
\thispagestyle{first}
\noindent{\small\sffamily\color{teal}PREPRINT\quad /\quad V2 / 19 DECEMBER 2026\par}
\vspace{15pt}
\noindent{\LARGE\bfseries\color{navy}The Distance between the Nucleolus and\\[4pt]
the Weights in Proper Weighted Voting Games\par}
\vspace{6pt}
\noindent\ifblind{\large\bfseries Anonymous manuscript}\else
{\large\bfseries Atsuhito Doi}\quad{\small Independent Researcher}\fi\par
\vspace{10pt}
{\small\centering\textbf{Abstract}\par}
\vspace{3pt}
\begingroup
\small\leftskip=27.3pt\rightskip=27.3pt
\noindent Kurz, Napel and Nohn bound the $\ell_1$ distance between the nucleolus and normalized voting weights by twice the largest weight divided by the smaller of the quota and its complement. We show that the factor two is sharp even for proper games with quota exactly one half. In our construction the light voters break ties among the heavy voters and receive more than their weight share. Two other sequences have nearly equal weights and give the light voters zero. In one sequence the quota approaches one half from above. In the other it approaches one. This second sequence uses componentwise minimum integer representations.\par
\vspace{2.2pt}
\noindent\textit{AI disclosure.} OpenAI's ChatGPT proposed constructions and proofs, assisted with the literature search, and drafted the manuscript and Lean code. In particular, dot in ChatGPT proposed the construction and proof of Theorem~2. The author takes responsibility for the paper.\par
\endgroup
\vspace{15pt}

\section{Introduction}
Consider a finite set $N$ of voters with nonnegative weights $w_i$ summing to one. For any vector $y$ write $y(S)=\sum_{i\in S}y_i$. In the game $v=[q;w]$ with $0<q<1$, a coalition $S$ wins if $w(S)\ge q$. Its worth is one if it wins and zero otherwise. A game is \emph{proper} if any two winning coalitions intersect. In particular, $q>1/2$ implies properness.

The nucleolus $\nu(v)$ lexicographically minimizes the list of excesses $v(S)-y(S)$, sorted in decreasing order, over imputations $y(N)=1$, $y_i\ge v(\{i\})$. Properness rules out two winning singletons, so this domain is nonempty. Put $\Delta=\max_i w_i$ and $\mu=\min\{q,1-q\}$. Kurz, Napel and Nohn \cite[Lemma~1]{KNN} give the bound
\begin{equation}\label{eq:R}
 R(q,w):=\frac{\mu}{\Delta}\norm{\nu(v)-w}\le 2.
\end{equation}
The ratio depends on the representation. For instance, $[11;6,5,5]$ and $[3;2,1,1]$ define the same game. The two minimal winning pairs force $y_1+y_2\ge1$ and $y_1+y_3\ge1$ for maximum excess zero. Thus $(1,0,0)$ is the nucleolus in both representations. Normalizing the quota and weights by the total weight gives $R=25/24$ and $R=1/2$, respectively.

Kurz \cite[Conjecture~6]{Kurz} conjectured that the factor two in \eqref{eq:R} could be replaced by one. Z.~He \cite{He} established the sharpness of the factor two for general weighted voting games, leaving open whether it remains sharp for proper games and for a fixed quota of one half. We resolve both questions.

Sections~2--4 adapt his averaging argument to games with nearly equal weights. Section~5 exploits the fact that increasing the heavy voters' weights can preserve the voting game while reducing the light voters' weight share.

\newpage
\section{Proper games with nearly equal weights}
An integer representation is \emph{minimum} if each voter's weight is at most that voter's weight in every nonnegative integer representation of the same game, allowing the quota to vary. Freixas and Kurz \cite{FK} establish existence for games with two voter types. 

\begin{theorem}\label{thm}
The supremum of $R(q,w)$ over representations of proper weighted voting games is two. In particular, there are two sequences with $R\to 2$ satisfying, respectively,
\begin{enumerate}
\setlength\itemsep{1pt}
\item[(i)] $q>1/2$ and $q\to 1/2$,
\item[(ii)] $q\to 1$ and the weights and quota arise by normalizing a minimum integer representation.
\end{enumerate}
In both sequences, $\Delta/\mu\to0$ and $\max_i w_i/\min_i w_i\to1$. Every voter is pivotal in some coalition and absent from some winning coalition.
\end{theorem}

\subsection*{Choosing the parameters}
Fix integers $r\ge t\ge2$ and $H\ge t$. Give each of $t$ light voters $H-1$ votes and each of $m$ heavy voters $H$ votes. We will choose $m\ge r$ below. We want $r$ to be the smallest number of heavy voters who can block a proposal even if everyone else supports it.

Let $W$ be the total weight. Set the integer quota $Q$ one vote above the weight remaining when $r$ heavy voters are absent.
\[
 W=mH+t(H-1),\qquad Q=W-rH+1.
\]
Without $r$ heavy voters, at most $Q-1$ votes remain. Without just $r-1$, the remaining voters have $Q+H-1$ votes. Thus the minimum number of heavy voters in a winning coalition is $h=m-r+1$.

A coalition of type $(a,c)$ has $a$ heavy and $c$ light voters. The two boundary types satisfy
\begin{equation}\label{eq:boundary}
 hH+(t-1)(H-1)=Q,\qquad (h-1)H+t(H-1)=Q-1.
\end{equation}
In particular, a coalition with exactly $h$ heavy voters needs at least $t-1$ light voters to win.

Consider all coalitions of type $(h,t-1)$. Each heavy voter belongs to a fraction $h/m$ of them, and each light voter to a fraction $(t-1)/t$. For the averaging argument we want the former fraction to be larger. Substituting $h=m-r+1$ gives
\[
 \frac hm>\frac{t-1}{t}
 \quad\Longleftrightarrow\quad
 1-\frac{r-1}{m}>1-\frac1t
 \quad\Longleftrightarrow\quad m>t(r-1).
\]
We take the smallest such integer, $m=t(r-1)+1$. This leaves a gap of exactly $1/(mt)$ between the two frequencies.

Normalize by dividing the quota and all weights by $W$. Then $1/2<q=Q/W<1$ because $2Q-W=(r(t-2)+1)H-t+2>0$ and $W-Q=rH-1>0$. Also, $2h-m=(t-2)(r-1)+1>0$, so any two winners share a heavy voter.

Every coalition of type $(h,t-1)$ is minimal winning by \eqref{eq:boundary}. Since $2\le h<m$ and $1\le t-1<t$, each voter belongs to some such coalition and is absent from another. This proves the claims about pivotal voters and veto power.

\newpage
\section{The nucleolus and the distance to the weights}
\begin{lemma}
The nucleolus and the prenucleolus both pay $1/m$ to each heavy voter and zero to each light voter.
\end{lemma}
\begin{proof}
The prenucleolus minimizes the same sorted list of excesses as the nucleolus over all real vectors $y$ satisfying $y(N)=1$. We show that the first step, minimizing the maximum excess, already selects a unique vector on this larger domain.

Let $L$ denote the set of light voters. For an efficient vector $y$, write $z=y(L)$ for their total payoff and
\[
 f(y)=\min_{S:\,v(S)=1} y(S)
\]
for the smallest payoff of a winning coalition. The largest excess among winners is $1-f(y)$. Let $\mathcal F$ consist of all coalitions of type $(h,t-1)$. Since each member of $\mathcal F$ wins, the minimum over all winners cannot exceed the average over $\mathcal F$.

In this average, each heavy voter's payoff occurs with coefficient $h/m$ and each light voter's with coefficient $(t-1)/t$. Indeed, a uniform draw from $\mathcal F$ selects $h$ of the $m$ heavy voters and $t-1$ of the $t$ light voters uniformly within each class. No symmetry of $y$ is required. Thus
\begin{equation}\label{eq:average}
 f(y)\le\frac{1}{|\mathcal F|}\sum_{S\in\mathcal F}y(S)
 =\frac hm(1-z)+\frac{t-1}{t}z
 =\frac hm-\frac{z}{mt}.
\end{equation}
For $z>0$ this is strictly below $h/m$. If $z<0$, averaging instead over all coalitions of type $(h,t)$ gives $f(y)\le (h/m)(1-z)+z<h/m$.

The proposed vector pays every winner at least $h/m$ and every member of $\mathcal F$ exactly $h/m$. Losing coalitions have nonpositive excess at this vector. Its maximum excess is therefore $1-h/m$. Any vector doing at least as well must have $f(y)\ge h/m$, so $z=0$. Each payoff $y(S)$ for $S\in\mathcal F$ must then equal the average $h/m$ in \eqref{eq:average}.

For any two voters of the same class, choose a member of $\mathcal F$ containing the first and omitting the second. Exchanging them preserves the type and the coalition payoff, so their individual payoffs coincide. Since $z=0$ and $y(N)=1$, this gives exactly the proposed vector. It is an imputation because no singleton wins.
\end{proof}

\noindent\textit{Example.} For $t=r=2$ and $H=3$ we obtain $[8;3,3,3,2,2]$. Each heavy voter belongs to four of the six coalitions of type $(2,1)$ and each light voter to three. Their average payoff is $2/3-z/6$. The nucleolus is $(1/3,1/3,1/3,0,0)$.

\subsection*{Distance}
The light voters lose their total weight share $t(H-1)/W$, and the heavy voters gain it in equal parts. The $\ell_1$ distance counts both the loss and the gain. Since $\mu=1-q=(rH-1)/W$ and $\Delta=H/W$, we obtain
\begin{equation}\label{eq:ratio}
 \norm{\nu(v)-w}=\frac{2t(H-1)}{W},\qquad
 R(q,w)=\frac{2t(H-1)(rH-1)}{HW}.
\end{equation}
In the five-voter example the distance is $8/13$ and $R=40/39$. Thus the example already violates the proposed bound $R\le1$.

\newpage
\section{Proof of Theorem~\ref*{thm}}
\noindent\textbf{(i) Quotas near one half.}
Set $t=2$ and $H=r+1$. Then $W=(2r+1)(r+1)-2$. Substitution into $q=Q/W$ and \eqref{eq:ratio} gives
\[
 q=\frac12+\frac{r+1}{2W},\qquad
 R=\frac{4r(r^2+r-1)}{(r+1)W}\longrightarrow 2
 \quad(r\to\infty).
\]
The quotas approach one half from above. At $q=1/2$ the former loser of type $(h-1,2)$ would win, since $Q-1>W/2$.

\medskip\noindent\textbf{(ii) Minimum integer representations.}
Set $r=t=H=k\ge2$. There are $k^2-k+1$ heavy voters of weight $k$ and $k$ light voters of weight $k-1$. The number of voters receiving zero is $k$. Now $W=k^3$ and
\[
 q=1-\frac{1}{k}+\frac{1}{k^3},\qquad
 R=2\left(1-\frac1k\right)\left(1-\frac1{k^2}\right)\longrightarrow 2
 \quad(k\to\infty).
\]
To prove minimality, let $a_i$ be the weight of voter $i$ in any nonnegative integer representation of the same game with quota $Q'$. Write $a(S)=\sum_{i\in S}a_i$. For any winner $S$ and loser $T$, we have $a(S)\ge Q'>a(T)$. Since both sums are integers, $a(S)-a(T)\ge1$.

\smallskip\noindent\textit{Comparing the two classes.}
Fix a heavy voter $i$ and a light voter $j$. Choose a coalition of type $(h,k-1)$ containing $i$ and omitting $j$. Replacing $i$ by $j$ turns this winner into a loser by \eqref{eq:boundary}. Cancelling the weights of the common voters gives $a_i-a_j\ge1$ for every such pair.

\smallskip\noindent\textit{Bounding each light weight.}
Fix a light voter $j$ and now choose a coalition $S$ of type $(h,k-1)$ containing $j$. Remove all $k-1$ light voters and add $k-2$ heavy voters from the $m-h=k-1$ heavy voters outside $S$. The resulting coalition $T$ loses because its original weight is $(h+k-2)k=Q-1$.

Denote the added heavy voters by $i_1,\ldots,i_{k-2}$ and the removed light voters other than $j$ by $j_1,\ldots,j_{k-2}$. Pair $i_s$ with $j_s$ for each $s=1,\ldots,k-2$. Each exchange increases the weight by at least one, yet removing $j$ as well makes the total fall by at least one. Hence
\[
 1\le a(S)-a(T)=a_j-\sum_{s=1}^{k-2}(a_{i_s}-a_{j_s}),
 \qquad a_j\ge1+(k-2)=k-1.
\]
For $k=2$ the sum is empty. Every heavy voter therefore has weight at least $k$. Our representation attains all the lower bounds simultaneously.

In both sequences $\Delta/\mu=H/(rH-1)\to0$ and the weight ratio $H/(H-1)$ tends to one. The upper bound \eqref{eq:R} completes the proof.\hfill$\square$

\newpage
\section{A quota of exactly one half}
\begin{theorem}\label{half}
Among representations of proper games with $q=1/2$, the supremum of $R$ is two. It is approached by constant-sum games with $\Delta\to0$ in which every voter is pivotal, no voter has veto power and all nucleolus payoffs are positive.
\end{theorem}
\begin{proof}
Fix an integer $k\ge1$ and put $\ell=2k+1$. Give $2k$ heavy voters weight $H$ each and $\ell$ light voters weight one each. Normalize by $W=2kH+\ell$ and set $q=1/2$ throughout. For any $H>\ell/2$,
\[
 (k-1)H+\ell<W/2=kH+\ell/2<(k+1)H.
\]
Thus a strict majority of heavy voters wins outright. With exactly $k$ heavy voters, a coalition needs a majority of the light voters. Exactly one of each complementary pair wins, so the game is constant-sum and proper. The minimal winning types are
\[
 (k+1,0)\qquad\text{and}\qquad(k,k+1).
\]
Each voter belongs to some coalition of the second type and is absent from another.

\smallskip\noindent\textit{Computing the nucleolus.}
At $H=k+1$ both types weigh $(k+1)^2$. Since $(k+1)^2=(D+1)/2$ for $D=2k(k+1)+\ell$, this integer quota gives the same game and a homogeneous representation. By Peleg's theorem \cite{Peleg}, its normalized weights are the nucleolus. Thus for every $H>\ell/2$,
\begin{equation}\label{eq:pay}
 \nu_H=\frac{k+1}{D},\qquad \nu_L=\frac1D,\qquad z_*:=\ell\nu_L=\frac{\ell}{D}.
\end{equation}

For a direct proof, take any efficient vector $y$ and let $z$ be its total light payoff. Averaging within each minimal winning type as in Section~3 gives
\[
 f(y)\le\min\{A(z),B(z)\},\quad
 A(z)=\frac{k+1}{2k}(1-z),\quad
 B(z)=\frac{1-z}{2}+\frac{k+1}{\ell}z=\frac12+\frac{z}{2\ell}.
\]
The decreasing and increasing lines meet at $z_*$, uniquely maximizing their minimum. The vector in \eqref{eq:pay} pays each minimal winner this common value and gives losers nonpositive excess. Every winner contains a minimal winner, and the payoffs in (5) are positive. Thus (5) minimizes maximum excess. Any other minimizer must have $z=z_*$ and every coalition of the second type must attain its average. Swapping two voters of the same class in such coalitions forces equal payoffs within each class. This proves uniqueness.

\smallskip\noindent\textit{Measuring the distance.}
Now take $H=\ell^2$. The light voters receive $\ell/D>\ell/W$, and the heavy voters lose the same amount in total. Since $\Delta=H/W$,
\[
 R(1/2,w)=\frac{\ell/D-\ell/W}{H/W}
 =\frac{2k\ell+1}{2k(k+1)+\ell}-\frac1\ell
 \longrightarrow 2.
\]
Also $\Delta<1/(2k)$. The upper bound follows from \eqref{eq:R}.
\end{proof}

\noindent The weight ratio here is $\ell^2$. The same game admits smaller integer heavy weights, as the homogeneous representation shows. Theorem~\ref{half} does not impose either of the additional weight restrictions in Theorem~\ref{thm}.

\newpage
\section*{Comparing the three sequences}
In Theorem~1 the light voters lose their entire weight share. In Theorem~2 they gain because the voting rule still gives them the deciding vote in a tie, even as their combined weight becomes negligible relative to one heavy voter.

\begin{center}
\small
\renewcommand{\arraystretch}{1.35}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\hline
Sequence & Quota & Heavy/light weight ratio & Total light payoff \\
\hline
Theorem~1(i) & $q\downarrow 1/2$ & $(r+1)/r\to1$ & $0$ \\
Theorem~1(ii) & $q\to1$ & $k/(k-1)\to1$ & $0$ \\
Theorem~2 & $q=1/2$ & $(2k+1)^2\to\infty$ & $\ell/D\sim 1/k$ \\
\hline
\end{tabular*}
\end{center}

\noindent\textit{Example at the fixed quota.}
Take $k=2$. There are four heavy and five light voters. The minimal winning types are $(3,0)$ and $(2,3)$. With heavy weight $3$ and light weight one, both types weigh nine. The nucleolus pays $3/17$ to each heavy voter and $1/17$ to each light voter. Here $R=0$.

Increasing the heavy weight to $25$ leaves the winning coalitions unchanged. The light voters' total weight share falls from $5/17$ to $5/105$, while their total payoff stays at $5/17$. Thus
\[
 R=\frac{5/17-5/105}{25/105}=\frac{88}{85}>1.
\]
Both calculations use the normalized quota $1/2$. Even for this single game, changing the weights alone moves the ratio from zero to above one.

\medskip
\small
\noindent\textit{Formal verification.} Lean~4.24.0 checked the lower bound in Theorem~1(i) and a separate general upper bound. Theorem~1(ii) and Theorem~2 are not formalized.

\small
\let\section\subsection


\begin{thebibliography}{9}
\setlength{\itemsep}{1pt}
\bibitem{FK} Freixas, J., and S. Kurz (2014). \href{https://doi.org/10.1016/j.mathsocsci.2013.10.005}{On minimum integer representations of weighted games}. \emph{Mathematical Social Sciences} \textbf{67}, 9--22.
\bibitem{He} He, Z. (2026). \href{https://doi.org/10.5281/zenodo.25148048}{What controls nucleolus approximation in weighted voting?} Zenodo preprint, version 1.0, 13 December. \href{https://doi.org/10.5281/zenodo.25148048}{doi:10.5281/zenodo.25148048}. The Zenodo record was removed on 18 December 2026. The citation refers to the original PDF.
\bibitem{Kurz} Kurz, S. (2014). \href{https://arxiv.org/abs/1405.0823v1}{Ready for the design of voting rules?} arXiv:1405.0823v1.
\bibitem{KNN} Kurz, S., S. Napel, and A. Nohn (2014). \href{https://doi.org/10.1016/j.econlet.2014.01.041}{The nucleolus of large majority games}. \emph{Economics Letters} \textbf{123}(2), 139--143.
\bibitem{Peleg} Peleg, B. (1968). On weights of constant-sum majority games. \emph{SIAM Journal on Applied Mathematics} \textbf{16}(3), 527--532.
\end{thebibliography}
\end{document}